\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.28in,textheight=8.88in,headheight=15pt,headsep=17pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,fancyhdr,xcolor,needspace}
\usepackage{hyperref}
\definecolor{navy}{RGB}{24,52,77}
\definecolor{sea}{RGB}{0,97,101}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Arithmetic mapping tori of a prescribed surface},pdfauthor={Saijun Wang},
pdfsubject={Effective classification and counting of monodromies},
pdfkeywords={arithmetic Kleinian groups, surface bundles, pseudo-Anosov maps, invariant trace field}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\secx}[1]{\Needspace{7\baselineskip}\section[#1]{\color{navy}#1}}
\newcommand{\para}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1}\enspace}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathrm{PSL}_2(\C)}
\newcommand{\SL}{\mathrm{SL}_2(\C)}
\newcommand{\Mod}{\mathrm{Mod}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Arithmetic mapping tori of a prescribed surface}
\author{Saijun Wang}
\date{December 20, 2026}
\makeatletter
\renewcommand{\maketitle}{\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}\@title\par}\vspace{8pt}
{\large \@author\par}\vspace{2pt}{\small \@date\par}
\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Given only the genus and number of punctures of an orientable surface, we give an algorithm that lists the mapping classes with arithmetic hyperbolic mapping torus. It outputs finitely many pairs consisting of a finite group of symmetries and a pseudo-Anosov map normalizing that group. Up to extended conjugacy, every answer is a symmetry times a nonzero power of the corresponding map. We reconstruct candidate fiber groups from traces attached to vertices and edges of a short graph and decide which candidates are actual fibers. For closed surfaces of genus $g$, the number of classes up to conjugacy of nonzero powers is $\exp(\Theta(g\log g))$. The lower bound holds within one commensurability class of manifolds. We also give a separate procedure for computing the invariant trace field from a single pseudo-Anosov action.
\end{abstract}

\secx{Introduction}
Which mapping classes have arithmetic hyperbolic mapping tori? Salter asks this in Problem~2.19 of the K3 list \cite{K3}. A single example supplies infinitely many more by taking powers. A symmetry of the fiber can also change the monodromy without changing a suitable cyclic cover. We give a finite description that keeps track of these symmetries.

Let $S=S_{g,p}$ be the connected orientable surface of genus $g$ with $p$ punctures and put $N=-\chi(S)=2g-2+p>0$. We allow puncture permutations. The group $\Mod(S)$ preserves orientation, and $\Mod^\pm(S)$ also allows orientation reversal. Write $M_f$ for the mapping torus of $f\in\Mod(S)$, with stable letter acting by $f_*$. Thurston's hyperbolization theorem for bundles \cite[Theorem~0.1]{Th} and the Nielsen--Thurston classification \cite{FM} identify the finite-volume hyperbolic case with pseudo-Anosov monodromy. Arithmeticity refers to the holonomy lattice in $\PP$ \cite{MR}.

\begin{theorem}[Effective classification]\label{class}
There is an algorithm with input $(g,p)$ and output a finite list $(F_i,a_i)_{i=1}^r$. Each $F_i\le\Mod(S)$ is finite, $|F_i|\le 42N$, and $a_i$ is pseudo-Anosov with $a_iF_i a_i^{-1}=F_i$. For every $f\in\Mod(S)$,
\[
\begin{aligned}
 M_f\text{ is arithmetic hyperbolic}\quad
 &\Longleftrightarrow\quad hfh^{-1}=u a_i^j\\
 &\text{for some } i,\ h\in\Mod^\pm(S),\ u\in F_i,\ 0\ne j\in\Z.
\end{aligned}
\]
The algorithm gives every element of each $F_i$ and each $a_i$ as words in fixed generators. It can return exactly one pair per class under conjugacy of nonzero powers. The list satisfies $r\le\exp(CN\log(N+1))$ for an effective absolute constant $C$.
\end{theorem}

Write $f\sim f'$ when $f^m$ and $(f')^n$ are conjugate in $\Mod^\pm(S)$ for some nonzero integers $m,n$. This is dynamical commensurability in the sense of Calegari, Sun and Wang \cite[Definition~2.5]{CSW}, with the convention on conjugators specified above. We only take covers in the circle direction. In general fibered commensurability one may also pass to finite covers of the fiber. Different fibrations of one manifold must be counted separately if their monodromies fail our test.

\begin{theorem}[Counting]\label{asym}
Let $A_g$ denote the number of $\sim$-classes of arithmetic hyperbolic monodromies of the closed orientable surface of genus $g$. For all sufficiently large $g$,
\[
        \exp(cg\log g)\le A_g\le\exp(C'g\log g)
\]
for absolute constants $c,C'>0$. For the lower bound one may take finite covers of a single closed arithmetic manifold, no two of the selected covers admitting a common connected finite cover regular with abelian deck group over each.
\end{theorem}

\subsection{Relation to earlier work}
Bowditch, Maclachlan and Reid \cite{BMR} proved finiteness up to cyclic commensurability for a fixed noncompact fiber and classified the once-punctured torus case. Cheetham-West, Lee and Miller \cite{CLM} proved the closed fixed-genus finiteness theorem, obtained a finiteness theorem for admissible surface subgroups up to conjugacy and gave effective upper bounds. For a related result with a rank hypothesis, Zevenbergen \cite{Zev} proves finiteness of ordinary commensurability classes of closed arithmetic hyperbolic three-manifolds of bounded rank.

A bound on the number of classes alone gives no stopping rule for a search through monodromy words. The method below lists potential images of the fiber, decides which of them occur, and computes all monodromies for each image. The virtual cyclicity of pseudo-Anosov centralizers is classical \cite{McC}. Rafi, Selinger and Yampolsky \cite[Theorem~1.1]{RSY} bound generators for a centralizer in terms of a supplied mapping class. In our problem no mapping class is supplied.

Masters \cite{Masters} and Kahn and Markovi\'c \cite{KM} count surface subgroups in a fixed hyperbolic manifold. Here the ambient arithmetic manifold varies, but the subgroup has to be a fiber. In the opposite direction, factorial growth from finite covers appears in counts by volume \cite{BGLM,BGLS}. In Section~\ref{lower} we change the fibration to prescribe the genus on every cover and separate the covers even after forgetting the fibration. The stronger separation asserted there is pairwise. We make no claim about a transitive closure of relations on unmarked manifolds.

\subsection{Outline and conventions}
A pleated fiber carries a short graph. Its diameter can be large, so traces of generators based at a single point need not have useful bounds. Instead, at each vertex we record two short based elements. Along an edge, mixed traces recover the change of coordinates between the two ends. The coordinates cancel around loops. This gives the full fiber up to conjugation and keeps the number of possibilities per entry polynomial in $N$ once the field has been fixed.

Arithmeticity gives an ambient lattice containing the whole normalizer of each genuine fiber. In that lattice we distinguish actual fibers from groups merely commensurable with them. The last computation uses a finite coset table and a greatest common divisor. These steps prove Theorem~\ref{class} and the upper bound in Theorem~\ref{asym}. The bound counts outputs. No practical running-time bound is claimed.

Section~\ref{test} treats a different input, the action of one monodromy on the surface group. It gives an independent test and computes the invariant trace field asked about in Remark~(5) of \cite[Problem~2.19]{K3}. Section~\ref{braid} gives a family on the five-punctured sphere for which the arithmetic possibilities can be eliminated by hand. The classification does not require a description of the full commensurator from the dynamics, a further direction raised in Remark~(2) of that problem.

\para{Surfaces with boundary.}
For pointwise fixed boundary, apply the theorem after replacing the boundary circles by punctures, and take the inverse image of the answer. Boundary twists disappear under this map and leave the interior bundle unchanged \cite{FM}. The theorem about finite subgroups is stated in the punctured group. The three-punctured sphere and surfaces of nonnegative Euler characteristic give empty lists.

\para{Input and output.}
Choose the usual marked surface model with the presentation
\[
 \Pi_{g,p}=\langle x_i,y_i,c_j\mid\prod_{i=1}^g[x_i,y_i]\prod_{j=1}^p c_j=1\rangle.
\]
The $c_j$ are peripheral. Fix any uniform geometric generating system for $\Mod(S)$ and record the induced automorphisms up to inner automorphism. For example, lift closed-surface twist generators away from the punctures, include point pushes along generators of the successively punctured surfaces by the Birman sequence, and add half twists interchanging adjacent punctures \cite{FM}. Include a reflection for extended words. The actions are computable by tracing standard loops in a triangulation. For a sphere one may start the pure construction at three punctures and for a torus at one. We use the convention that conjugation by the positive stable letter induces the monodromy.

\para{Exact operations.}
We represent a complex algebraic number by its minimal polynomial and isolating data for the chosen root. We use algorithms for field operations, embeddings, integral bases and integer lattices \cite{Cohen}, for real quantifier elimination and sampling semialgebraic sets \cite{BPR}, and the usual linear algebra of quaternion orders \cite{Voight}. Matrices in $\PP$ are compared up to sign after determinant-one normalization. For background on discrete groups, limit sets, thin parts and cusps we use \cite{Rat,MR}. Whenever two marked finite-volume hyperbolic manifolds are identified by their fundamental groups we use the rigidity theorems of Mostow, Prasad and Marden \cite{Mos,Pra,Mard}, in the form of \cite[Theorem~1.10]{Groups}. We use this theorem for isomorphisms of lattices, never for an isolated isomorphism of fiber subgroups.

\para{Algorithm at a glance.}
For $N\le0$ or $S_{0,3}$ return the empty list. Otherwise perform the following steps in order.
\begin{enumerate}
\item Compute trace and graph bounds from $N$. Fill finitely many graphs with algebraic data and recover one matrix group per consistent record (Sections~\ref{bounds}--\ref{local}).
\item Test the canonical order and construct an ambient lattice for every passing group. Compute a finite presentation for a torsion-free subgroup and the ambient cosets (Section~\ref{order}).
\item Decide whether the given group itself is a fiber of the required type, obtaining a marked bundle and a membership test in the positive case (Section~\ref{fiber}).
\item Compute the normalizer quotient, extract the finite kernel and a primitive translation by integer arithmetic, and merge duplicates (Section~\ref{families}).
\end{enumerate}
Whenever a proof uses simultaneous searches, dovetail all candidates, for instance by increasing the total encoding length of the data and their certificates. No negative answer relies on a search having run for a long time. Section~\ref{test} gives an independent test when a mapping class is supplied.

\secx{Short loops and arithmetic bounds}\label{bounds}
Let $\Gamma<\PP$ be the holonomy group of an arithmetic bundle, $H$ the image of its fiber, $k$ the invariant trace field and $d=[k:\Q]$. The subgroup generated by squares is denoted by a superscript $(2)$. For a subgroup $L<\PP$ denote by $J_L$ the inverse image of $L^{(2)}$ in $\SL$. We use the definitions
\[
 k_L=\Q\big(\tr X:X\in J_L\big),\qquad
 B_L=\operatorname{span}_{k_L} J_L,\qquad k=k_\Gamma .
\]
For a lattice these are the invariant trace field and invariant quaternion algebra, respectively. The first field also equals the field generated by traces of squares \cite[Chapter~3]{MR}. Traces here are taken on lifts. Both signs are included in $J_L$.

Recall the quaternion description \cite[Chapters~8--9]{MR}. An arithmetic Kleinian lattice is, up to conjugacy, commensurable with the projective norm-one group of an order in a quaternion algebra over a number field with one complex place, ramified at all real places. An order is a unital subring that is a full lattice over the ring of integers. At the complex place the algebra is a matrix algebra, and reduced trace and norm are trace and determinant. We use the resulting arithmeticity criterion in Section~\ref{test}.

The field $k$ has one complex place, represented by the distinguished embedding and its conjugate. Traces of determinant-one lifts of elements of $\Gamma^{(2)}$ are algebraic integers in $k$. At each real embedding the norm-one elements of the invariant quaternion algebra are conjugate into $\mathrm{SU}(2)$. In the cusped case $d=2$, since the presence of a nontrivial unipotent forces $B_\Gamma$ to split over $k$, leaving no real places. Thus the displayed complex embedding and its conjugate are the only possible exceptions to $|\sigma(\tr U)|\le 2$.

\para{A metric on the fiber.} We justify the geometric input for any hyperbolic bundle, independently of arithmeticity. The fiber is incompressible and type-preserving. The fibration restricts nontrivially to each cusp torus, with kernel generated by its puncture curve. Conjugating in the full group permutes the peripheral classes of the fiber up to conjugation in $H$. Thus an accidental parabolic is impossible. More precisely, an element of $H$ parabolic in the lattice lies in a conjugate of a cusp group, so it lies in the corresponding conjugate of the cyclic kernel. Each orbit of punctures gives one cusp. Its distinct punctures give distinct $H$-conjugacy classes of maximal parabolic subgroups, since distinct punctures represent nonconjugate peripheral subgroups on the surface.

For a closed fiber a finite maximal lamination obtained from a pants decomposition can be realized by a pleated surface \cite[Theorems~5.3.6 and 5.3.9]{CEG}. In the punctured case straighten an ideal triangulation. Send each lifted vertex to the fixed point of its peripheral subgroup and use a geodesic ideal triangle for each lifted face, with gluing along the image edges. Distinct lifted vertices have distinct images. Otherwise distinct maximal peripheral subgroups would commute, contradicting faithfulness. Going around a puncture, the dilation of the peripheral holonomy on horospheres is one. Thus the horocyclic sections glue to give a complete cusp. We obtain a complete hyperbolic metric on $S$ of area $2\pi N$ and an equivariant $1$-Lipschitz map $\HH^2\to\HH^3$.

\begin{lemma}\label{short}
Set $s=\lceil\log_2(1000(N+1))\rceil$ and $L=10s$. At every point of $S$ of injectivity radius at least $\eta=1/10$ there are two noncommuting based loops of length at most $L$.
\end{lemma}
\begin{proof}
Lift the point to $x$ and put $R=L/2$. If the elements moving $x$ by at most $2R$ commute, they lie in a cyclic subgroup $C$ of the surface group. The image of the open $R$-ball in $\HH^2/C$ embeds into $S$, since any identification of two points of that ball uses an element moving $x$ by less than $2R$.

For hyperbolic $C$ use Fermi coordinates about the core, with metric $dr^2+\cosh^2r\,du^2$. The equidistant circle through $x$ has length at least $2\eta$. Take a segment of length $\eta$ from $x$ on this circle, then extend normally away from the core a distance $R-1$. The strip lies in the image of the ball. Its area is at least $\eta\sinh(R-1)$ since $\cosh(r+t)/\cosh r\ge\cosh t$ for $r,t\ge0$. For parabolic $C$ use a horocycle and move toward the expanding end, with factor $e^t$. For trivial $C$ the disk itself suffices. Each lower bound exceeds $2\pi N$.
\end{proof}

\para{An explicit degree bound.}
The degree scale is motivated by the arithmetic Margulis lemma of Fr\k{a}czyk, Hurtado and Raimbault \cite[Theorem~C]{FHR}, based on Breuillard's height gap \cite{Br}. We use the almost-law method of Thom \cite[Proposition~3.1]{Thom} and Chen, Hurtado and Lee \cite{CHL}, specialized to a free pair. The proof below supplies its own constants and uses the invariant trace field directly. The enumeration is independent of the upper bounds in \cite{CLM}.
\begin{lemma}\label{deg}
For $m=512$, $W=24m^3$ and $D=10+4WL$, one has $d\le D$. In particular $d=O(\log(N+1))$.
\end{lemma}
\begin{proof}
For a punctured surface one may simply use $D=2$ in all subsequent bounds. Only the closed case needs proof. Choose a thick point, which exists by the surface thick-thin decomposition, and a pair as in Lemma~\ref{short}. Take determinant-one lifts $A,B$ of their squares, moving a common point in $\HH^3$ by at most $2L$. They freely generate. Indeed a nonabelian two-generator subgroup of a closed hyperbolic surface group has infinite index by the rank of a finite cover, hence is free of rank two, and a generating pair is a basis. Here one can take a compact core in the infinite cover, a surface with boundary, and use that finitely generated free groups are Hopfian \cite{Rob}.

For $1\le i\le m$ put
\[
 U_i=[B^{2i}A^i B^{-2i}, B^{2i+1}A^i B^{-(2i+1)}].
\]
Take commutators of consecutive pairs, iterating in a balanced binary tree until one word $U$ remains. By Schreier rewriting \cite{Rob}, the conjugates $B^jAB^{-j}$, $j\in\Z$, are a free basis of the kernel of the exponent map to $\langle B\rangle$. Disjoint sets of basis letters at each branching show that $U$ is nontrivial. Each leaf has length at most $20i+4\le24m$, and the depth multiplies length by at most $m^2$.

At a real place the pair is unitary. Some $1\le i\le m$ has $\|A^i-I\|\le2\pi/m$ by the circle pigeonhole principle on the eigenangle. In operator norm, for unitaries $P,Q$,
\[
 \|[P,Q]-I\|\le 2\|P-I\|\|Q-I\|,
 \qquad \|[P,Q]-I\|\le2\|P-I\|.
\]
Use the first inequality at that leaf and the second along its path, interchanging the arguments if needed. Thus $\|U-I\|\le8\pi^2/m$, giving $|2-\tr U|\le16\pi^2/m<1/2$ there. At the complex place $|\tr U|\le 2 e^{WL}$ by displacement. Since the manifold is closed and the word is nontrivial, $2-\tr U\ne 0$. Taking the absolute field norm gives
\[
             1\le 16 e^{2WL} 2^{-(d-2)} .
\]
This implies the stated bound.
\end{proof}

\begin{lemma}\label{sys}
All loxodromics of $\Gamma$ have translation length at least
$\delta=(1+40\cdot 2^D)^{-2}$. The same lower bound holds for essential nonperipheral closed geodesics of the pleated surface.
\end{lemma}
\begin{proof}
Two distinct algebraic integers in $k$ with absolute values at most $2$ at the real places differ by at least $2^{-(d-2)}$ in the chosen embedding, by taking the norm of the difference. If $G$ lifts a loxodromic of length $\ell$, the traces $\tr(G^{2j})$, $1\le j\le 1/\ell$, are distinct by the eigenvalue moduli and have absolute value at most $2e$. Packing disks of half the separation gives at most $(1+12\cdot 2^D)^2$ such values. This implies the weaker displayed bound. Apply the Lipschitz map and type preservation for the last assertion.
\end{proof}

\secx{Recovering the fiber group by local traces}\label{local}
We use the surface thick--thin decomposition at injectivity radius $\eta=1/10$, below $\operatorname{arsinh}(1)$ \cite{Buser,Hummel}. A generating system based at a single point can have very long loops. The following construction stores the change of coordinates along each edge of a graph. All traces used for this purpose come from loops of logarithmic length.

\begin{lemma}\label{net}
There is a connected graph mapped to $S$ inducing a surjection on fundamental groups, with vertices in the $\eta$-thick part, at most $10^5 N$ vertices, at most $10^7 N$ edges and edge lengths at most $E=10(D+10)$.
\end{lemma}
\begin{proof}
Take a maximal $r$-separated subset of the thick part in the ambient surface distance, where $r=1/100$. The embedded $r/2$-disks are disjoint and have area at least $\pi r^2/4$. Thus there are at most $8N/r^2$ vertices. Join pairs within $3r$ by shortest arcs. There are at most $100$ neighbors per vertex by packing the $r/2$-disks in an embedded $3.5r$-disk. A path in the thick part can be followed by a graph path, allowing initial and final arcs of length at most $r$. Indeed, subdivide into pieces shorter than $r$ and connect the division points to nearest vertices. Each discrepancy loop lies in an embedded disk of radius $5r$ about a vertex and contracts.

The thin components are cusps and annuli. Each annulus has core length $\ell\ge\delta$ and half-width $w$ satisfying $\cosh w=\sinh\eta/\sinh(\ell/2)$ by the displacement formula. Thus $w\le\log(4/\delta)$. Add one crossing edge per annulus, joining the endpoints of a perpendicular crossing to nearby vertices by arcs of length at most $r$. Its length is at most $2\log(4/\delta)+2r<E$. There are at most $3g-3+p$ annuli. The thick part together with these crossings carries $\pi_1 S$, by van Kampen, since the boundary circles already generate the groups of the thin components. The approximation argument gives the required surjection. Extra edges lying outside those paths cause no problem.
\end{proof}

\begin{prop}\label{records}
One can compute a finite list of finitely generated subgroups of $\PP$ given by algebraic matrices, containing a conjugate of every possible arithmetic fiber group of type $S$. At most $\exp(CN\log(N+1))$ entries are required, allowing spurious entries.
\end{prop}
\begin{proof}
We first describe the data that exist for a genuine fiber. At each vertex $v$ take the squares of a pair from Lemma~\ref{short}, with lifts $A_v,B_v$ in local coordinates. These form an irreducible pair. Indeed the original pair generates a rank-two free group, by the proof of Lemma~\ref{deg} in the closed case and the subgroup theorem for free groups \cite{Rob} in the punctured case. Its squares still freely generate a rank-two group, whereas a reducible pair generates a solvable group. Write
\[
        (X_{v,0},X_{v,1},X_{v,2},X_{v,3})=(I,A_v,B_v,A_vB_v).
\]
We recall the two-generator trace calculation of Fricke and Vogt (see Goldman \cite{Goldman}). These four matrices form a basis of $M_2(\C)$. By Cayley--Hamilton and the identity
\[
 BA=-AB+\tr(A)B+\tr(B)A+(\tr(AB)-\tr(A)\tr(B))I
\]
they span the algebra of the pair, which is full by Burnside's theorem \cite{Burn}. In dimension two this follows directly. If the algebra contains a matrix with distinct eigenvalues it contains both diagonal matrix units in an eigenbasis, and irreducibility then supplies both off-diagonal units. Otherwise subtract a scalar from a nonscalar matrix and conjugate to obtain the unit $E_{12}$. Multiplying by a matrix with nonzero lower left entry produces a matrix with distinct eigenvalues. Record the three nonconstant traces of the basis. They determine the pair up to conjugacy, since they determine its multiplication table and all automorphisms of the matrix algebra are inner.

Choose one orientation per edge. Let $P_e$ for $e=(v,w)$ transport the coordinates of $w$ to those of $v$ along the edge. More precisely, choose lifts of all vertices to the universal cover and use the deck transformation carrying the chosen lift of $w$ to the endpoint of the lifted edge from the chosen lift of $v$, in the holonomy representation. Independent changes of vertex coordinates act by $P_e\mapsto C_vP_e C_w^{-1}$. Record the sixteen numbers
\[
                  \tr(X_{v,i}P_e X_{w,j}P_e^{-1}),\qquad 0\le i,j\le3.
\]
The trace pairing is nondegenerate, so these determine the four transported matrices. The equations intertwining the pairs determine $P_e$ uniquely in $\PP$. For a candidate record, solve first for each irreducible pair and then for the edge transports. Require an invertible intertwiner with the prescribed conjugation of all four basis elements. Discard inconsistent data and deficient bases. Equivalently the four transported matrices computed using the inverse trace Gram matrix determine a linear transformation of the algebra, which must be inner.

One can carry out the vertex step by a quadratic equation. For a proposed triple $(x,y,z)=(\tr A,\tr B,\tr AB)$ take either root $r$ of $r^2-zr+1=0$ and use
\[
 A=\begin{pmatrix}x&-1\\1&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&r\\-1/r&y\end{pmatrix},\qquad
 AB=\begin{pmatrix}1/r&xr-y\\0&r\end{pmatrix}.
\]
The trace Gram matrix depends only on $(x,y,z)$ by the multiplication formulas. Thus this model passes the basis test whenever any irreducible model does. The simultaneous linear equations for an edge intertwiner then have either no invertible solution or a unique projective solution, because the source matrices span the full algebra. One may test the determinant polynomial on a basis of the solution space. Use inverse transports on reversed edges. If local choices differ, all transports change by $C_vP_eC_w^{-1}$ and these changes telescope along paths.

Products along loops for a spanning-tree generating system now give the required group up to conjugacy, by Lemma~\ref{net}. The extra based loops used to define the pairs need not be part of this generating system. In particular the fundamental cycle products recover the full $H$, even though the vertex pairs consist of squares. There is no bound required on the displacement of an edge label $P_e$ in the independently chosen coordinates. Geometrically the transported loop traverses $e$, then the loop at $w$, then $e^{-1}$. Normality of the square subgroup implies that all recorded numbers for an actual fiber are traces of lifts of elements of $\Gamma^{(2)}$. The paths used for the record are based at points of the pleated surface. The longest loop in the formulas has length at most $8L+2E$. Hence the distinguished modulus is at most
\[
                         T=2^{\,2(4L+E)+2},
\]
and all real-place moduli are at most $2$. Here $D=O(\log(N+1))$ and $\log T=O(\log(N+1))$.

\para{Counting all choices.}
Listing edge endpoints bounds the number of labeled graphs by $\exp(O(N\log(N+1)))$. For an individual trace the monic minimal polynomial has degree at most $D$ and integer coefficients of absolute value at most $4^D T^2$, by the elementary symmetric functions. Thus there are $\exp(O(\log^2(N+1)))$ possible individual values, enumerable by factoring polynomials and isolating roots.

Let $K$ be the subfield of $k$ generated by the whole record, in its displayed embedding. At most $\lfloor\log_2D\rfloor$ entries suffice to generate $K$, by adjoining an element outside the current field until done. Enumerating these choices costs
$\exp(O(\log^2(N+1)\log(D+1)))$. For a fixed such embedded $K$ of degree at most $D$, every embedding other than the displayed one and its conjugate extends only to real places of $k$. Require the bound $2$ at every such embedding, and $T$ at the displayed one and its conjugate. This is a finite, effective test on the preceding list. The norm of a nonzero difference shows that distinct retained entries are separated by at least $4^{-D}$ in the displayed embedding, also when this embedding is real. Hence at most $(1+2T4^D)^2$ choices remain per position. There are $O(N)$ positions. Multiplication of these bounds proves the proposition.

\para{Enumeration in the forward direction.}
Compute $L,D,E,T$ from $N$ and form the finite pool of roots above. Form every embedded field generated by at most $\lfloor\log_2D\rfloor$ pool entries, including $\Q$, rejecting degree larger than $D$. For each field take only pool entries belonging to it and satisfying the embedding bounds. For each connected labeled multigraph up to the two bounds of Lemma~\ref{net}, allowing loops and repeated edges, try all assignments from this restricted pool to the $3|V|+16|E(\text{graph})|$ slots. Orient edges and choose a spanning tree deterministically. Perform the matrix tests and take the products along fundamental cycles. Unused entries need not be realized by words in the group obtained. Spurious groups are dealt with below. Neither a pleated metric nor the short loops themselves are inputs.
\end{proof}

\secx{Computing the ambient lattice}\label{order}
All searches below use exact algebraic arithmetic. They do not require a prior presentation of the candidate $H$. We explain the steps in enough detail to distinguish an effective list from a bound on its cardinality.

\para{The canonical order.}
For each candidate let $J$ be the full inverse image of $H^{(2)}$ in $\SL$. It is generated by $-I$ and the lifted images of Schreier generators of the kernel of the mod-two exponent map from the free group on the input generators. Indeed, the quotient by all squares is the maximal elementary abelian two-quotient. Compute the $\Q$-linear span of $J$ by successive multiplication by generators and inverses inside a common matrix number field. It stabilizes in finite dimension. Start at the identity, and adjoin only words increasing the span. Equality with the span after one further multiplication implies stability under all words. The traces of a basis generate the field $k_H=\Q(\tr J)$.

Require $k_H$ to have exactly one complex place, with its given embedding nonreal. Require the $k_H$-span $B$ to be a quaternion algebra split at that place and ramified at every real place. These are finite linear algebra and signature tests. One may require dimension four, complex span $M_2(\C)$, and positive definite reduced norm at the real places. The dimension and span conditions identify the complexification with the matrix algebra and imply central simplicity by descent.

Choose four basis words $V_i$ over $k_H$, and set $M=\sum_i\OO_{k_H}V_i$. Form the trace-dual lattice
\[
   M^\#=\{X\in B:\tr(XV_i)\in\OO_{k_H}\text{ for all }i\}.
\]
Start with $M_0=M+\OO_{k_H}I$. For a symmetric generating set $\mathcal S$ of $J$, form $M_{j+1}=M_j+\sum_{s\in\mathcal S}M_js$. Reject as soon as $M_j$ is not contained in $M^\#$. Otherwise stop at equality and use $\OO=M_j$. This terminates because $M^\#/M_0$ is finite whenever the initial inclusion holds, and each strict enlargement increases the subgroup order by a factor at least two.

If all traces are integral the inclusion always holds by multiplication of words. At equality the module contains all words and is spanned by words, so is exactly the order $\OO_{k_H}[J]$. Elements of an order have integral reduced trace. The tests use an integral basis and integer lattice arithmetic after clearing denominators. This procedure also decides integrality of all traces of $J$ for any input satisfying the algebra tests. Indeed rejection requires a nonintegral pairing of a linear combination of words with a basis word.

\para{Why a genuine fiber passes.}
For a true fiber $k_H\subseteq k$. It cannot be real. Otherwise the irreducible representation on $J$ and its complex conjugate have the same character, hence are conjugate by the trace-pairing argument. An orientation-reversing isometry would centralize $H^{(2)}$, fixing the attracting points of all its loxodromics. These points are dense on the whole sphere at infinity because $H^{(2)}$ is a nonelementary normal subgroup of a lattice. This is impossible. Every extension of a nonreal embedding of $k_H$ to $k$ is nonreal, and the conjugate embedding restricts differently. The unique complex place therefore gives $k_H=k$. The span is the invariant quaternion algebra of $\Gamma$ since it lies inside it and has dimension four. Integrality was recalled in Section~\ref{bounds}.

\begin{lemma}\label{normalorder}
For a passing candidate the group
\[
 G=\{b\in\PP:b\OO b^{-1}=\OO\}
\]
is a computable arithmetic lattice containing the entire normalizer of $H$ in $\PP$. One can compute a torsion-free normal subgroup $\Lambda$ of finite index in $G$, a presentation for $\Lambda$, coset representatives and membership tests.
\end{lemma}
\begin{proof}
The normalizer inclusion follows from the definition of $J$. Let $\Lambda$ be the projective image of the elements of $\OO^1$ congruent to $1$ modulo $3\OO$, where the superscript denotes reduced norm one. It is normal in $G$ and torsion-free by the integral level-three lemma applied to left multiplication on the integral lattice $\OO$ (compare \cite[Proposition~6.7]{FM}). For completeness, a nontrivial torsion element would give one of prime order $\ell$, of the form $1+3^rA$ with $r\ge1$ maximal. In its $\ell$-th power minus the identity, the lowest entrywise $3$-adic valuation is $r+v_3(\ell)$ by the binomial expansion, a contradiction. Indeed a finite-order lift congruent to the identity must be the identity, and a projectively finite-order lift is of finite order. The group $\Lambda$ is a lattice by the quaternion construction \cite{MR,Voight}, since the reduction map on $\OO^1$ has finite image. The group $G$ is discrete by the bounded search below. Consequently $[G:\Lambda]<\infty$.

\para{Bounded matrix enumeration.}
Put $o=(0,1)$ in the upper half-space $\C\times\R_{>0}$. Given rational $R\ge1$, enumerate every $b\in G$ with $\cosh d(o,bo)\le R$.

For a determinant-one lift the squared Frobenius norm is $2\cosh d(o,bo)$, the same for its inverse. At the distinguished place the Frobenius norm of $bXb^{-1}$ is at most $2R\|X\|_{\rm F}$.

At each real place the reduced norm is preserved, since conjugation on $B$ is $k_H$-linear and norm preserving. This norm is positive definite there. Thus the images of a fixed integral basis of $\OO$ lie in computable bounded subsets of its Minkowski lattice. Enumerate them by bounding the integer coordinates using the inverse basis matrix. Solve the simultaneous linear intertwining equations for each tuple. Invertible solutions are unique projectively because the complex span is full. Retain only exact order equalities and the prescribed bound on displacement. This proves local finiteness and permits bounded enumeration of $\Lambda$ by testing whether a determinant-one lift lies in $\pm(1+3\OO)$.

For later use compute a rational $c>1$ with
$\cosh d(o,\gamma o)\ge c$ for every nonidentity $\gamma\in\Lambda$. It suffices to search up to $R=2$ since $\Lambda$ is torsion-free. All the tests below use exact algebraic numbers, including the coordinates of ideal vertices. Real quantifier elimination is available for boundedness, inclusion and intersection tests.

\para{Certifying the entire Dirichlet cell.}
Page \cite{Page} gives algorithms for arithmetic Kleinian groups. We spell out the stopping rule for our subgroup $\Lambda$, including its noncompact cells, since the compact bound will also be used to test conjugacy of two different fibers. We use the classical finite-sidedness and presentation results recalled in \cite[Section 1.4, Theorem 2]{Page}. For integer $j\ge2$ intersect the finitely many closed half-spaces
\[
  d(x,o)\le d(x,\gamma o),\qquad \gamma\in\Lambda,\quad
               \cosh d(o,\gamma o)\le j
\]
to form $P_j$. The true closed Dirichlet cell $P$ is contained in every $P_j$. Run the following certifications by dovetailing over $j$ and auxiliary data.

\begin{enumerate}
\item Require the ideal boundary of $P_j$ to be finite, possibly empty. It is computable by taking the closure in the closed Klein ball and intersecting the sphere. At each ideal point seek two independent parabolic translations of $\Lambda$ stabilizing it, using bounded enumeration with increasing bounds. Independence is tested over $\R$ on the translation vectors. Move that point to infinity by an algebraic change of coordinates. Write $o=(u,h)$ in this chart and let one translation have vector $v$. Every $y=\gamma o=(u',h')$ satisfies
\[
                h'\le U=\frac{|v|}{\sqrt{2(c-1)}} .
\]
Indeed the displacement cosine of that translation at $y$ equals $1+|v|^2/(2h'^2)$ and is at least $c$ by conjugation.
\item Check that no orbit point in this chart has $h'>h$. If one does, translate horizontally by the two independent translations to bring it into their closed fundamental parallelogram, keeping its height. The resulting box of heights $[h,U]$ is compact. Enumerate all orbit points in this box using a computable upper bound on distance cosine from $o$. Reject this $j$ if a higher point is found.
\item Seek horoballs with disjoint closures in $\HH^3$, one per ideal point, of rational heights $Z>U$ in their respective charts. Require that $P_j$ in each closed horoball be a vertical product $Q\times[Z,\infty)$ with $Q$ bounded, and that the closed remainder $C$ after deleting the open horoballs be compact. These are semialgebraic conditions. If there are no ideal points use $C=P_j$. Find a rational $B_0$ bounding $\cosh d(o,x)$ on $C$, by testing successive integers. Check every half-space up to $\cosh d(o,\gamma o)\le 2B_0^2-1$ on $C$. Any violation at $x$ would imply $d(o,\gamma o)<2d(o,x)$, hence is detected by this finite test.
\item For $x=(w,t)$ in a vertical product, twice $t$ times the difference of the two distance cosines is
\[
 2t(\cosh d(x,y)-\cosh d(x,o))
 =\frac{|w-u'|^2+t^2+h'^2}{h'}-\frac{|w-u|^2+t^2+h^2}{h}.
\]
It is nondecreasing in $t$ since $h'\le h$. Its value at $Z$ is nonnegative by the compact test. Thus the certificate proves $P_j=P$ on all of $\HH^3$.
\end{enumerate}

For termination, $P$ is finite-sided since $\Lambda$ is a lattice, so $P_j=P$ for all large $j$. Each ideal endpoint of $P$ is parabolic. Indeed the ray from $o$ to it is distance minimizing from the image of $o$ in the quotient, hence eventually lies in one lifted cusp by compactness of the truncated quotient. The ideal set is semialgebraic and contained in the countable set of parabolic fixed points, so is finite. Each cusp has two independent translations. An orbit point higher than $o$ in the chosen cusp chart would cut off infinity by the displayed cosine formula.

Above the finitely many hemispherical faces only vertical faces remain. At that height the polygon has interior, since the ray from $o$ passes through interior points of the cell. The horizontal polygon is bounded, since otherwise its positive-area interior and convexity give infinite volume. Deep disjoint cuts thus leave a compact remainder. These facts ensure a successful certificate. A trial with unfindable parabolics never blocks a later trial.

Record the face-pairing elements directly from the defining bisectors, removing redundant half-spaces. The Poincar\'e presentation has the inverse relations and the edge-cycle relations with exponent one, since stabilizers are trivial. Faces, edges and their images are determined by algebraic tests. We now have a finite presentation with known generator matrices. Words for known members can always be obtained by enumerating words and comparing the matrices.

\para{All ambient cosets.}
For $b\in G$ choose $\lambda\in\Lambda$ with $\lambda bo\in P$. Every nonidentity element of $\Lambda$ has displacement cosine at least $c$ there by normality. Thus $\lambda bo$ lies in $C$, since the chosen parabolic at any cusp has smaller displacement cosine above $Z>U$. Enumerating $G$ up to $B_0$ therefore meets every left $\Lambda$-orbit on $G$. Remove repetitions by the level-three membership test. This supplies the desired finite coset table and generators of $G$.
\end{proof}

\secx{Recognizing an actual fiber}\label{fiber}
Here $H\le G$ has passed the tests in Section~\ref{order}. It is nonelementary. A finite subgroup has real traces, and in an infinite elementary discrete group the square subgroup fixes a common point at infinity (use the preserved one- or two-point set). Both alternatives violate the tests. Finite-index subgroups of $H$ thus have trivial centralizer in $\PP$.

\begin{prop}\label{actual}
One can decide whether $H$ itself is a fiber group of a finite-volume hyperbolic bundle with fiber $S$. In the positive case one obtains an explicit lattice $E=H\rtimes\langle z\rangle$ of finite index in $G$, the fibration character, and a surface marking.
\end{prop}
\begin{proof}
Compute generators for $H_0=H\cap\Lambda$ by rewriting the kernel of $H\to G/\Lambda$ via its generating words. A presentation for $H$ is unnecessary. We use the following weak form of the subgroup dichotomy for finite-volume hyperbolic three-manifold groups \cite[Theorem 3.20]{AFW}, \cite[(K.13)--(K.15)]{Groups}. For a finitely generated subgroup, either a finite-index subgroup of it is a virtual retract or it is commensurable inside the ambient group with the fundamental group of a fiber in a finite cover. Here a virtual retract is a retract of a finite-index subgroup containing it. The geometric part uses tameness (Agol \cite{AgT} and Calegari--Gabai \cite{CG}) and Canary's covering theorem \cite{Can}. The retraction part uses virtual specialness and quasiconvexity results. See Agol \cite{AgH}, Wise \cite{Wise}, Haglund \cite{Hag} and Chesebro, DeBlois and Wilton \cite{CDW} for ingredients and \cite[(G.9), (K.13)--(K.15)]{Groups} for the deduction. In the second alternative we explicitly allow the use of a further finite-index subgroup of the fiber.

\para{Two finite certificates.}
The parallel searches adapt Aschenbrenner, Friedl and Wilton \cite[proof of Lemma~4.17]{AFW}. We retain a normal core so that we can test the original subgroup, including its possible finite extension over a surface fiber.

List finite-index subgroups of $\Lambda$ by transitive permutation actions of its finite presentation, taking point stabilizers. These come with membership tests, presentations and Schreier generators by Reidemeister--Schreier rewriting \cite[Section~6.1]{Rob}. Run the next two searches in parallel.
\begin{enumerate}
\item Seek a subgroup $U$ of finite index in $H_0$ and a finite-index $D_0\le\Lambda$ containing $U$ that retracts onto $U$. Specify generators for $U$ as words in $H_0$ and certify finite index by a coset list as in the next search. Test $U\le D_0$. Specify images of the generators of $D_0$ by words in $U$, check the relators by matrix equality and check that the generators of $U$ are fixed. To perform the last check write these generators in $D_0$ by word enumeration after testing inclusion.

\item Seek $K\le H_0$ of finite index in $H$, normal in $H$, and a finite-index $D_1\le\Lambda$ with $D_1=K\rtimes\langle t\rangle$. The certificate consists of a finite tuple of words in $H_0$ generating $K$, a finite list $h_i\in H$ including $1$, and the following verifications.
\begin{itemize}
\item For every generator of $H$ and its inverse $s$, express each $h_i s$ as $k h_j$ by a word $k$ in the proposed generators of $K$. This proves $H=\bigcup_i K h_i$. Express the conjugates by $s$ of the generators of $K$ by $K$-words, proving normality.
\item Check $K\le D_1$ and $t\in D_1$. Express all generators of $D_1$ over $K,t$ and certify that both $t$ and $t^{-1}$ conjugate the generators of $K$ into $K$.
\item Supply an integer character $\psi:D_1\to\Z$ with $\psi(t)=1$ and $\psi(K)=0$, checking the relators and generator values. Every word now has form $k t^i$, with $i$ its value under $\psi$. Hence $K=\ker\psi$ inside $D_1$.
\end{itemize}
\end{enumerate}
All witness words are part of the dovetailed enumeration. It never asks an undecided membership question in $K$ or $H$ while testing an unsuccessful certificate. After the second certificate, membership in $K$ means membership in $D_1$ and vanishing of $\psi$. Remove duplicate cosets at this point.

\para{Why the search ends.}
If some finite-index subgroup of $H_0$ is a virtual retract, the first certificate exists. Otherwise take a fiber $P$ in a finite-index subgroup $P\rtimes\langle t_0\rangle$ of $\Lambda$ with $P$ commensurable with $H_0$. The core in $H$ of $H_0\cap P$ is normal in $H$ and has finite index in both $H$ and $P$. A positive power $t=t_0^r$ preserves this core $K$ because $P$ is finitely generated and has only finitely many subgroups of a given index. Thus $D_1=K\rtimes\langle t\rangle$ gives the second certificate. These are existence arguments for the termination of the searches. We never have to construct a special cube complex or an unknown cover in advance.

Reject on the first certificate. If $H$ were an actual fiber with stable letter $s$, then $s\in N_{\PP}(H)\le G$. Some positive power $s^j$ belongs to $D_0$, which has finite index in $G$. It normalizes $H_0$ since $\Lambda$ is normal in $G$. After taking a further power we may assume $s^j$ normalizes $U$, since $H_0$ is finitely generated and has only finitely many subgroups of index $[H_0:U]$. Its retraction has the same conjugation action on $U$. The centralizer of $U$ is trivial, so $s^j$ equals its retraction in $U\le H$, contradicting the bundle projection.

\para{Distinguishing a fiber from a finite extension of one.}
In the second outcome $H,D_1\le N_G(K)$. Set
\[
       M=[G:\Lambda][\Lambda:D_1],\qquad m=M!,\qquad z=t^m.
\]
In $N_G(K)/K$ the group $\langle tK\rangle$ has index at most $M$. The coset action has kernel contained in $\langle tK\rangle$ and containing $(tK)^m$. Therefore $\langle zK\rangle$ is normal, being characteristic in that cyclic kernel. For each generator $h$ of $H$ exactly one sign satisfies
\[
                 hzh^{-1} z^{-\epsilon_h}\in K,\qquad \epsilon_h\in\{1,-1\}.
\]
Compute it by the membership test already obtained. This sign is defined algebraically and requires no assumption about ends. For $p>0$ the ordinary space $S_{g,p}\times\R$ has one topological end. Our test concerns the direction in an infinite cyclic quotient.

If a sign is negative, reject. Indeed any actual bundle group $\Gamma'$ with fiber $H$ lies in $G$ and has finite index there by finite covolume. Some $z^r$, $r>0$, would then lie in $\Gamma'$. It would have nonzero bundle projection since $H/K$ is finite while $zK$ has infinite order. The displayed equality modulo $K\subset H$ would force conjugation by $h$ to negate that nonzero integer, which is impossible.

If every sign is positive, $zK$ centralizes $H/K$ and consequently $z$ normalizes $H$. As $\langle z\rangle\cap H=1$, we have
\[
             E=\langle H,z\rangle=H\rtimes\langle z\rangle,\qquad
             D'=\langle K,z\rangle\triangleleft E .
\]
Here $D'$ has index $m$ in $D_1$ and $E/D'\simeq H/K$ is finite. In particular $E$ is a lattice. The factorial bound is deliberately crude.

\para{Effective membership and presentation.}
For $x\in G$ one has $x\in D'$ precisely when $x\in D_1$ and $m\mid\psi(x)$. Test $h_i^{-1}x\in D'$ on the finite transversal of $H/K$. Success for some $i$ is equivalent to $x\in E$ and gives
\[
               \chi(x)=\psi(h_i^{-1}x)/m,\qquad H=\ker(\chi:E\to\Z).
\]
This also decides membership in $H$. A presentation for $D'$ follows by Schreier rewriting. Adjoin the finite coset representatives to obtain a presentation for $E$, with the identity representative set to $1$, the conjugation relations on generators of $D'$ and the multiplication table of representatives up to $D'$-words. Such words are found by positive searches. These relations reduce every word to a $D'$-word times one representative, proving completeness of the presentation.

\para{Torsion and the exact surface type.}
Run the following searches simultaneously.
\begin{enumerate}
\item Enumerate words $x$ of $E$ and integers $r\ge2$ testing $x\ne1$ and $x^r=1$ by exact matrix equality. If found, reject, since such an element lies in $H$.
\item Seek an isomorphism of $(E,\chi)$ with a pseudo-Anosov surface bundle group with its projection to $\Z$. If the given tuple generating $H$ has length $l$, it suffices to try all orientable types $(g',p')$ of negative Euler characteristic with
\[
           2g'+\max(0,p'-1)\le l ,
\]
by the rank of the first homology of the kernel. Include all these types, even if they differ from the input, omitting $S_{0,3}$, which has no pseudo-Anosov. Enumerate mapping class words and certify pseudo-Anosov type uniformly \cite[Theorem 4.7]{Bar}, using the absolute trace test $|\tr A|>2$ in complexity one as in Section~\ref{small}. Construct the semidirect product presentation. Enumerate maps in both directions with proofs of the relators and inverse compositions in the two finite presentations, checking projection values on the generators. Proofs of trivial words may always be enumerated as products of conjugates of relators and inverses.
\end{enumerate}
If $E$ has no torsion, its quotient is an orientable finite-volume hyperbolic manifold. A compact core is irreducible, with empty or toroidal boundary. The projection is onto and its kernel $H$ is finitely generated and nonelementary. By Stallings' theorem \cite{St} this projection is induced by a fibration. The fiber is orientable because the total space and the base are oriented. Its Euler characteristic is negative by nonelementarity, and the monodromy is pseudo-Anosov by hyperbolicity. Thus the second search succeeds whenever the first cannot.

Finally the number of $H$-conjugacy classes of maximal parabolic subgroups of $H$ is exactly the puncture count of any actual fiber realization, by Section~\ref{bounds}. Its Euler characteristic is intrinsic as well. The isomorphism just certified respects peripherals by rigidity of the two lattices. In the punctured case it is important to keep the peripheral subgroups, since the abstract free group alone need not determine the surface. Once $p'$ is known, $\chi=2-2g'-p'$ determines $g'$. The surface type read from this certificate is therefore uniquely determined. Reject a different type and retain the surface marking $\Pi_{g,p}\to H$ in the remaining case.
\end{proof}

\secx{Computing every monodromy}\label{families}
Fix a retained $H$ with its marking and put $V=N_G(H)/H$. This uses the full normalizer in $\PP$ by Lemma~\ref{normalorder}. It contains $E/H=\langle zH\rangle$ with finite index.

\subsection{Finite data for a virtually cyclic group}
Traverse the finite coset space $G/E$ by left multiplication by the generators and their inverses, starting at $E$. Membership in $E$ decides equality of cosets. Stop when the queue is exhausted. For each representative $y$, check $yHy^{-1}=H$ on the generators in both directions by the membership test for $H$. The answer is constant on $yE$. For the surviving $q$ cosets take representatives $y_i$. This gives all of $V$ with effective normal forms
\[
             (y_i H)(zH)^n,\qquad n=\chi(y_i^{-1}y)
             \quad\text{when }y\in y_i E .
\]
In particular no search for unbounded powers is needed to multiply these normal forms.

Restriction of conjugation gives an injection $V\to\Out(H)$ by triviality of the centralizer of $H$. The action preserves the collection of conjugacy classes of maximal parabolic subgroups, now identified with the peripheral subgroups of the marked surface. By Dehn--Nielsen--Baer \cite[Theorems 8.1 and 8.8]{FM} it gives elements of $\Mod^\pm(S)$. To express the image of any representative $y$ as a word, let $P:\Pi_{g,p}\to H$ be the marking. Enumerate extended words $w$ and inner conjugators $k\in H$, testing
\[
        yP(x)y^{-1}=kP(w_*x)k^{-1}
               \quad\text{on the specified generators }x\text{ of }\Pi_{g,p}.
\]
This is a positive search with a guaranteed witness. The orientation sign is the sign of that word. When a word preserves orientation it can also be found using the orientation-preserving generators alone.

Put $b=(zH)^{q!}$. As before, $\langle b\rangle$ is an infinite cyclic normal subgroup of $V$. Define
\[
               V_0=C_V(b)\cap\Mod(S).
\]
Here and below we identify $V$ with its image in $\Mod^\pm(S)$. The class $zH$ belongs to $V_0$ by the certified bundle marking. An element inverting $b$ has finite order, since a power lies in $\langle b\rangle$ and must be fixed by conjugation by this element. Thus $V_0$ contains every orientation-preserving element of infinite order in $V$.

To compute $V_0/\langle b\rangle$, refine the $q$ cosets by exponents $0,\ldots,q!-1$ and test commutation with $b$ and orientation on this finite list.

\subsection{Computing the finite group and a primitive lift}\label{extract}
Write $d_0=[V_0:\langle b\rangle]$ and let $c_1=1,c_2,\ldots,c_{d_0}$ represent the cosets. Using the normal forms above, compute integers
\[
                c_i^{d_0}=b^{s_i}.
\]
Indeed $d_0$ annihilates each element of the finite quotient, and the exponent of $zH$ can then be divided by $q!$. Define $n_i(v)$ by $vc_i=c_{\pi_v(i)}b^{n_i(v)}$. The transfer to the central cyclic subgroup \cite[Section~10.1]{Rob}, written additively and divided by the index, gives the map
\[
                 \tau(v)=\frac1{d_0}\sum_i n_i(v).
\]
It is additive. Indeed $n_i(vw)=n_{\pi_w(i)}(v)+n_i(w)$, and $b$ is central in $V_0$. Thus $\tau(b)=1$ and $\tau(c_i)=s_i/d_0$. Put
\[
  e=\gcd(d_0,s_1,\ldots,s_{d_0})=n_0d_0+\sum_i m_i s_i>0
\]
using the extended Euclidean algorithm. The pair associated with $H$ is
\[
 \boxed{\displaystyle
  F=\{\,c_i b^{-s_i/d_0}:d_0\mid s_i\,\},
  \qquad a=b^{n_0}c_1^{m_1}\cdots c_{d_0}^{m_{d_0}} .}
\]
The displayed product has a specified order, so no commutation among the $c_i$ is assumed. Each coset has at most one element in $\ker\tau$, and the formula lists precisely these elements. The image is $(e/d_0)\Z$ and $\tau(a)=e/d_0$, yielding
\[
        V_0=F\rtimes\langle a\rangle,\qquad
        \{v\in V_0: |v|=\infty\}=\{u a^j:u\in F,\ j\ne0\}.
\]
\para{Order of the symmetry group.}
By Nielsen realization \cite{Ker,FM}, $F$ acts isometrically for some complete finite-area hyperbolic metric on $S$. The quotient orbifold has negative Euler characteristic $-N/|F|$. For any orientable hyperbolic signature, $-\chi_{\rm orb}\ge1/42$ by the Hurwitz signature bound \cite[Theorem~7.10 and proof]{FM}. To apply the numerical bound with cusps, replace each cusp by a cone point of order $m$ for sufficiently large $m$. This increases the characteristic by $1/m$ per cusp while keeping it negative. The compact signature bound therefore suffices. Thus $|F|\le42N$.

 The kernel $F$ is intrinsic to $V_0$ as its torsion subgroup. The primitive lift is determined up to multiplication by an element of $F$ and, if the positive direction is reversed, inversion.

\para{Intrinsic interpretation.}
In fact $V_0=C_{\Mod(S)}(b)$ in the chosen marking. The inclusion from left to right was built into the construction. A mapping class commuting with $b$ acts on the corresponding bundle by a fiber-preserving homeomorphism over the identity. One obtains it by an isotopy between the fiber map and its conjugate by a representative of $b$. It preserves total orientation. In the cusped case use a compact fiber with boundary, allowing its boundary circles to move by homeomorphisms. The fiberwise map then preserves the orientations induced on the boundary tori.

The group of this bundle is identified with the lattice $\langle H,z^{q!}\rangle$ by the marking. Rigidity gives an isometry inducing the bundle automorphism up to inner automorphism. It is orientation preserving by degree in the closed case. In the cusped case it has the same maps on peripheral groups up to the choices of basepoint paths. A maximal cusp group is self-normalizing and abelian, so these choices do not affect the degrees on boundary tori. The isometry therefore preserves orientation there as well. More explicitly, choose a basepoint path in the fiber so that the induced based automorphism restricts to the intended outer action on $H$. Choose the lift of the isometry implementing this based automorphism by conjugation, adjusting it by a deck transformation if necessary. The resulting class in $V$ centralizes $b$ by injectivity and belongs to $V_0$.

\begin{proof}[Proof of Theorem~\ref{class}, apart from deletion of repetitions]
For $v\in V_0$ of infinite order, the group generated by $H$ and a lift of $v$ is a lattice, since an infinite cyclic subgroup has finite index in a virtually cyclic group. It is torsion-free by the cyclic quotient and arithmetic by commensurability with $G$. A nonzero power of $v$ is a nonzero power of the pseudo-Anosov $zH$, by finiteness of $V_0/\langle b\rangle$. Hence $v$ is pseudo-Anosov, and its mapping torus shares a finite cyclic cover with the bundle for $zH$. This proves soundness.

Conversely an arithmetic mapping torus supplies a record in Proposition~\ref{records}. Its full holonomy fiber passes the order tests and the recognition procedure of Proposition~\ref{actual}. Its original stable letter belongs to $N_G(H)$ and has infinite order modulo $H$. The change of fiber marking preserves peripherals and so is an extended mapping class. In the computed marking the original stable letter is orientation preserving, and therefore lies in $V_0$. The formula in Section~\ref{extract} includes its exact mapping class, including any finite factor. This proves completeness. For each pair the normal forms can be translated to mapping class words by the preceding search on surface generators. The bound on the number of records bounds the number of pairs.
\end{proof}

\subsection{Removing repetitions by a finite conjugacy test}\label{merge}
All infinite-order elements in one family are equivalent under conjugacy of nonzero powers, because each has a nonzero power in $\langle b\rangle$. We give a uniform method of keeping exactly one pair per class.

\begin{lemma}
Two retained families have power-conjugate members if and only if their fiber groups are conjugate by an isometry of $\HH^3$, allowing reversal of orientation. This condition is decidable on the computed data.
\end{lemma}
\begin{proof}
For the forward implication realize the members by lifts in their normalizers as in the proof above. The marked group isomorphism on mapping tori of the equal powers carries one fiber group to the other, so Mostow--Prasad gives the isometry. Conversely, after conjugating the fiber groups to be equal, both bundle groups have finite index in the same discrete normalizer and contain $H$. Their intersection contains $H$ with infinite cyclic quotient and has finite index in both. Its generator induces powers of both monodromies up to a peripheral-preserving marking change. This proves the equivalence.

To decide it, handle orientation reversal by also trying the entrywise complex conjugate of the first group. It suffices to find an orientation-preserving conjugator. Denote the two orders by $\OO_1,\OO_2$. Any desired $x$ must send $\OO_1$ onto $\OO_2$ and $\Lambda_1$ onto $\Lambda_2$. The embedded centers must agree. First decide whether an order conjugator exists.

If it exists, reduce $xo$ by $\Lambda_2$ into its computed Dirichlet cell. At the reduced point every nonidentity element of $\Lambda_2$ has displacement cosine at least the constant $c_1>1$ computed for $\Lambda_1$ at $o$. Use the target cusp cuts of Lemma~\ref{normalorder}, increasing the heights if necessary for this value of $c_1$. Thus a computable compact part of the target cell contains a reduced image. The bounded basis-image search of that lemma applies with a basis of $\OO_1$ and the target lattice $\OO_2$, giving a finite test. At the real places any such conjugation preserves the reduced norm over the common center. If no conjugator exists, this trial fails.

Given one order conjugator $x_0$, all order conjugators are $G_2x_0$. Test just $y x_0$ for representatives $y$ of $E_2\backslash G_2$, since $E_2$ normalizes $H_2$. Test the two inclusions on generators by the two membership algorithms of Proposition~\ref{actual}. For a mirrored source use complex conjugation to transport the tests. This proves decidability.
\end{proof}

Conjugation of equal fibers identifies the normalizer quotients. Centralizing $b$ is equivalent to acting trivially by conjugation on some finite-index infinite cyclic subgroup, as can be checked on its intersection with $\langle b\rangle$. Thus the two groups $V_0$ correspond under the induced extended surface conjugacy. Their torsion kernels correspond and the primitive lifts differ at most by a finite factor and inversion. Deleting repetitions therefore preserves the entire families, completing Theorem~\ref{class} and the upper bound of Theorem~\ref{asym}.

\para{Membership for a given word.}
First discard mapping classes which are not pseudo-Anosov \cite{Bar}. For fixed $S$ one can use stretch factors and conjugacy \cite{BH,Pap,Tao}. If $A$ is the order of the action of $a$ on $F$, then $(ua^j)^{A|F|}=a^{jA|F|}$, hence $\lambda(ua^j)=\lambda(a)^{|j|}$. Compare positive powers until the target is reached or exceeded, then test both signs, all $u$ and also one reversing conjugation. Alternatively the uniform decision in Section~\ref{test} needs no surface-dependent conjugator bound. On a positive answer enumerate all words for a conjugator and all exponents by total length, checking the desired equality, which now has a witness. Neither membership procedure is required to construct the list.

\subsection{Two explicit low-complexity outputs}\label{small}
Put $L=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$, $R=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$. Take
\[
 A_1=LR=\begin{pmatrix}2&1\\1&1\end{pmatrix},\quad
 A_2=L^2R=\begin{pmatrix}3&2\\1&1\end{pmatrix},\quad
 A_3=L^2R^2=\begin{pmatrix}5&2\\2&1\end{pmatrix}.
\]
For $S_{1,1}$ use $\Mod(S_{1,1})=\mathrm{SL}_2(\Z)$ \cite{FM}. One can output $F_i=\{\pm I\}$ and $a_i=A_i$ for $1\le i\le3$ by Bowditch--Maclachlan--Reid \cite{BMR}, in the word convention of \cite[proof of Theorem~3.1]{GHH}. Interchanging the coordinates exchanges $L$ and $R$ and is allowed here. Each matrix is primitive modulo sign in $\mathrm{SL}_2(\Z)$ since a proper power of a hyperbolic integral unimodular matrix of determinant one has absolute trace at least $7$. The three fields are respectively $\Q(\sqrt{-3}),\Q(\sqrt{-7}),\Q(\sqrt{-1})$.

For example, in the first torus family take the central power $b=A_1^3$. The centralizer in $\mathrm{SL}_2(\Z)$ is generated by $-I$ and $A_1$, since in an eigenbasis its positive diagonal part is discrete cyclic and $A_1$ is primitive. The representatives $I,-I,A_1,-A_1,A_1^2,-A_1^2$ have $d_0=6$ and $s_i=0,0,2,2,4,4$. Only the first two pass the divisibility test. The gcd is $2$ and one may take $a=A_1$. Choosing a different transversal changes the integers but leaves the kernel unchanged.

For $S_{0,4}$ take $F_i=(\Z/2)^2$ acting by half-translations and let $a_i$ be induced by $A_i$ on the pillowcase. In fact every mapping class is induced by $x\mapsto Ax+t$ on the torus with the four points of order dividing two removed, where $2t=0$ and $A\in\mathrm{SL}_2(\Z)$, modulo the involution $x\mapsto-x$ \cite[Proposition 2.7]{FM}. The quotient gives a degree-two cover of the four-punctured sphere. Multiplication by two gives a degree-four cover of the once-punctured torus intertwining this affine map with $A$. Thus the two mapping tori have a common finite cover. Both hyperbolicity and arithmeticity agree, and the linear conjugators descend.

For both surfaces the hyperbolic, elliptic and parabolic matrix types give the usual complexity-one classification, with scalar matrices included in the periodic case. On the sphere, raising to twice the order of the linear action on the two-torsion removes the translation part. An invariant slope in the parabolic case gives an invariant essential curve for that power, and the hyperbolic eigenfoliations descend in the hyperbolic case. These examples use the known classification directly.

\secx{Many different classes in every large genus}\label{lower}
We construct one closed arithmetic three-manifold, take many covers of one degree, and change the fibration on each cover to attain the specified genus. A group-theoretic argument separates the resulting examples even if one forgets the fiber directions.

\subsection{An arithmetic manifold with two disjoint genus-two surfaces}
Our starting orbifold and the idea of pulling back transverse torus fibrations are due to Thurston, as recorded by Sullivan \cite[pp.~196--197]{Sul} and explained by Thurston \cite{ThCube}. See also Thurston and Weeks \cite{TW} for a related example. We specify the cover and the subsequent change of fiber class because we need two disjoint surfaces with connected joint complement and control of the genus increment. Start on $\R^3/\Z^3$ with order-two singular circles
\[
 (t,0,1/2),\qquad (1/2,t,0),\qquad (0,1/2,t).
\]
We verify the geometric input. The bisectors on the six cube faces have exactly one endpoint at each cube edge midpoint. They divide the boundary into twelve pentagons, each half-face having an extra vertex on its outer edge. To see the dodecahedral cellulation, rescale the cube to $[-1,1]^3$. Keep its eight corners. Move the endpoints $(\pm1,0,\pm1)$ of the two bisectors parallel to the $z$-axis to $(\pm\varphi,0,\pm1/\varphi)$, with $\varphi=(1+\sqrt5)/2$, and make the cyclic changes for the other four bisectors. These are the twenty vertices of the regular Euclidean dodecahedron. The segments of our graph join nearest neighbors, of distance $2/\varphi$.

Replace it by a regular right-angled hyperbolic dodecahedron. Opposite-face translations pair the corresponding regular pentagons by isometries. Around ordinary edge segments there are four right angles and around the bisectors two. The links at cube corners are eight spherical octants forming a sphere. At an edge midpoint four octants form a sphere with two order-two points, the two directions of the bisector. Thus the metric realizes exactly the indicated orbifold. The cell identifications preserve the regular tessellation, since any face symmetry extends to a symmetry of the dodecahedron.

The full tessellation group is the flag reflection group $[5,3,4]$. Indeed the flag simplex has successive dihedral angles $\pi/5,\pi/3,\pi/4$ and its remaining angles are right angles \cite{Cox}. A Gram matrix for its reflecting normals is
\[
       \begin{pmatrix}
       2&-\varphi&0&0\\
       -\varphi&2&-1&0\\
       0&-1&2&-2\\
       0&0&-2&4
       \end{pmatrix}.
\]
The leading minors are $2,3-\varphi,4-2\varphi,4(1-\varphi)$. Thus the conjugate form is positive definite. The reflections are integral over $\Z[\varphi]$ by the reflection formula. The orthogonal group over $\Z[\varphi]$ is discrete at the distinguished place by compactness at the other place and discreteness of the diagonal embedding of the ring. It contains this finite-covolume reflection group. The index is finite, proving arithmeticity for the tessellation group and the orbifold by the quadratic-form construction \cite{MR}.

Pass to the torus $T=\R^3/L_0$ with $L_0=\{(x,y,z)\in\Z^3:x+y\equiv0\pmod 2\}$. Use circle coordinates $X=(x+y)/2$ and $Z=z$ modulo one. The inverse image $B$ of the singular link has one $x$-circle, one $y$-circle and two $z$-circles. Their oriented homology vectors are
\[
                 (2,0,0),\ (0,2,0),\ (0,0,1),\ (0,0,1).
\]
The total vector and the sum for the $z$-circles lie in $2L_0$. Hence there are two mod-two characters of $T\setminus B$, the first taking every meridian to $1$, the second taking just the $z$-meridians to $1$. This follows from the exact sequence
\[
 H^1(T;\mathbb F_2)\longrightarrow H^1(T\setminus B;\mathbb F_2)
 \longrightarrow H^0(B;\mathbb F_2)\longrightarrow H^2(T;\mathbb F_2),
\]
whose last arrow takes Poincar\'e duals. Here we used the sequence of the pair $(T,T\setminus B)$ and the Thom isomorphism \cite{MS}.

Take $P=\{X=0\}$. The two $z$-circles lie at $X=1/4,3/4$. In the lattice basis $(1,1,0),(1,-1,0),(0,0,1)$ the characters $X$ and $Z$ are the first and third coordinates. The torus $P$ meets the first two circles once each and misses the other two. The second character restricted to $P\setminus B$ extends across the two punctures. Subtract a character of $T$ extending this restriction, possible since $P$ is a primitive subtorus. Now the joint character on $P\setminus B$ has image precisely $\langle(1,0)\rangle$.

The joint character defines a connected regular fourfold cover, completed with branching order two along every component. Indeed the character vanishes on squared meridians and is injective on every local stabilizer. All finite-order elements fix a point in $\HH^3$, so the kernel is torsion-free. Use the smooth local model $(u,w)\mapsto(u,w^2)$ with the branch curve in the $u$-direction. Denote the resulting closed arithmetic manifold by $M$ and the map by $\pi$. The preimage of $P$ consists of two surfaces $S_1,S_2$, each a double cover of a torus branched in two points, hence of genus two. Their joint complement is connected, since off $P$ there remain meridians with images $(1,0)$ and $(1,1)$ in the connected base complement. Collapsing the complement of two open product collars and mapping across each collar once around its own circle gives an epimorphism
\[
                  q:\Gamma_*=\pi_1 M\longrightarrow F_2=\langle a,b\rangle .
\]
Both surface groups map trivially. Indeed each surface is sent to the midpoint of its corresponding edge. Surjectivity follows by closing each crossing arc through the connected complement.

\subsection{Prescribing the genus in any of the covers}
Set $\alpha=\pi^*(dX+dZ)$. It is nonsingular even along the branch locus, since $X+Z$ restricts to a map of degree one with nonvanishing derivative on each branch circle. Its restriction to each $S_i$ has a period $1$. Indeed take a loop in $P\setminus B$ of $Z$-degree one and, if necessary, correct its monodromy by a puncture meridian.

A nonsingular integral closed form $\omega$ on a connected closed manifold gives a submersion to the circle by integration modulo $\Z$. The complete flow of a vector field $Y$ with $\omega(Y)=1$ trivializes this map over small intervals. The return map permutes the fiber components transitively, and a period-one loop implies there is just one component. Apply this to $\alpha$. The base fiber in $T$ is a torus meeting $B$ in four points. Riemann--Hurwitz \cite{FM} gives Euler characteristic $4\cdot0-4\cdot2=-8$ for its inverse image.

Let $M'\to M$ be any connected degree-$n$ cover induced from $q$. The inverse images of $S_1$ include a degree-one copy $S'$ since $q$ kills its group. Continue to denote the lifted form by $\alpha$. The same period proves primitivity and the fiber has Euler characteristic $-8n$.

On a small collar of $S'$ use the local real coordinate $X$ transverse to $S'$. The collar can avoid the $z$-circles. Choose a smooth nonnegative bump $\rho(X)$ with integral one and positive value at the central level. Extend $\beta=\rho(X)dX$ by zero. It represents the integral dual of $S'$ with the indicated coorientation.

The forms $\alpha+t\beta$ are nonsingular for all $t\ge0$. Away from branching the coefficient of $dX$ is positive, and at the branch points in the collar this holds along the branch direction. For integers $k\ge0$ they give primitive integral classes, by the period on $S'$. Their oriented kernel fields are homotopic.

Along $S'$ the forms $(1-s)\alpha+s\,dX$, $0\le s\le1$, are nonzero as ambient covectors. This follows from independence of $dX,dZ$ off the branch locus and evaluation on the branch direction at the ramification points. Thus the restriction of $\ker\alpha$ as an oriented plane bundle is homotopic to the tangent plane bundle of $S'$ with the orientation determined by $dX$. The common Euler class $e$ pairs with $[S']$ to give $\chi(S')=-2$ \cite[Corollary~11.12]{MS}. The Euler characteristic of the fiber is
\[
 \langle e,\operatorname{PD}[\alpha]+k[S']\rangle=-8n-2k,
 \qquad\text{so its genus is }1+4n+k.                         \tag{1}
\]
Here $\operatorname{PD}$ carries cohomology to homology. This calculation uses no uniformity assumption on the lifted monodromies.

\subsection{Separating the covers}
For $n\ge7$ let $m$ be the largest odd integer at most $n-2$. For each $m$-cycle $\sigma_i$ on $\{3,\ldots,m+2\}$ define
\[
 \pi_i(a)=(1\,2\,\ldots\,n),\qquad
 \pi_i(b)=(1\,2)\sigma_i,\qquad
 \theta_i=\pi_i q,\qquad H_i=\theta_i^{-1}(\operatorname{Stab}(1)).
\]
The $m$-th power of $\pi_i(b)$ gives $(1\,2)$, so these maps are onto $\mathfrak S_n$. Their kernels are distinct. Equal kernels would induce an automorphism fixing the long cycle and $(1\,2)$, hence the identity. There are $(m-1)!\ge(n-4)!$ choices. In this section $H_i$ denotes the entire degree-$n$ cover group.

\begin{lemma}\label{separate}
Each of these manifolds has a common finite regular abelian cover with at most a bounded number of others, uniformly in $n$.
\end{lemma}
\begin{proof}
If two such manifolds have a common cover as stated, Mostow rigidity gives $b_0\in\operatorname{Isom}(\HH^3)$, possibly orientation reversing, with
\[
  b_0[H_i,H_i]b_0^{-1}\le H_j,\qquad
  [H_j,H_j]\le b_0 H_i b_0^{-1}.                               \tag{2}
\]
Indeed the two common-cover subgroups contain the respective commutators and are identified by an isometry.

There are only boundedly many possibilities for $b_0$ modulo left multiplication by $\Gamma_*$. To see this, put $B_0=[\ker q,\ker q]$. It is nonelementary. The kernel of $q$ is nontrivial since $H_3(\Gamma_*;\Z)=\Z$ by asphericity whereas $H_3(F_2;\Z)=0$. It is normal in a cocompact lattice and therefore nonelementary, and its nontrivial derived subgroup is again normal in the lattice. Pick two loxodromics in $B_0$ with disjoint fixed-point pairs. Since $B_0\le[H_i,H_i]$ for every $i$, both conjugates belong to $\Gamma_*$. By a left multiplication arrange $b_0 o$ in a fixed compact fundamental set. The resulting isometries lie in a compact set by properness. The possible conjugates are then finite by discreteness, and the common centralizer of the two loxodromics is finite, since it fixes at least three boundary points individually. This proves the uniform assertion, replacing $H_j$ by a conjugate $J$ in $\Gamma_*$.

Fix $i$ and one reduced $b_0$. Suppose it works for $j$ and $l$ with $j\ne l$, using conjugates $J,L$ of $H_j,H_l$ in $\Gamma_*$. By (2),
\[
 [J,J]\le b_0 H_i b_0^{-1},\qquad
 b_0[H_i,H_i]b_0^{-1}\le L,\qquad
 [[J,J],[J,J]]\le L.
\]
But $\ker\theta_j\le J$ and $\theta_l(\ker\theta_j)$ is a nontrivial normal subgroup of $\mathfrak S_n$ because the two kernels are distinct and of equal index. It contains the perfect group $\mathfrak A_n$ \cite{Rob}. Hence $\theta_l([[J,J],[J,J]])$ contains $\mathfrak A_n$, whereas $\theta_l(L)$ fixes a point. This contradiction gives at most one target index per reduced isometry.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{asym}]
By the lemma and greedy selection a fixed positive fraction of these covers are pairwise without a common finite regular abelian cover. For any sufficiently large $g$ choose $n=\lfloor(g-1)/4\rfloor$ and $k=g-1-4n$ in (1). All selected covers fiber in genus $g$. Conjugacy of nonzero powers would give a common cyclic cover of the two mapping tori. Consequently
\[
              A_g\ \ge\ c_0(n-4)!,\qquad
              \log A_g\ \ge\ \tfrac14 g\log g-O(g).
\]
Every manifold used is a finite cover of the same $M$.
\end{proof}

\secx{An independent test for one input}\label{test}
The preceding construction answers a uniform listing question. For a single pseudo-Anosov one can bypass the genus-dependent list. The method adapts the search through isolated representations and rejection tests used by Casson and Manning \cite[Lemma~2.1 and Theorem~3.6]{Man}. See Kuperberg \cite[Lemma~5.7]{Kup} for geometric triangulations in the closed and cusped settings and Coulson, Goodman, Hodgson and Neumann \cite{CGHN} for computing arithmetic invariants. Our formulation works directly with the outer action, testing words only in the fiber group. We include the proof to make the input and the stopping rule explicit.

\begin{prop}\label{ind}
Given the action on generators representing the outer action of a pseudo-Anosov $f$ on $\Pi=\pi_1 S$, one can compute the two normalized complex-conjugate holonomy restrictions to $\Pi$, the invariant trace field of the bundle up to conjugation, and the arithmeticity of $M_f$.
\end{prop}
\begin{proof}
Choose a representative $f_*$ and a nonperipheral essential simple element $a$ and an element $b$ not commuting with $a$. For unknowns $\rho:\Pi\to\PP$ and $T\in\PP$, impose the surface relators and
\[
     T\rho(x)T^{-1}=\rho(f_*x) \quad(x\text{ a generator}),\qquad
     \tr^2\rho(c)=4 \quad(c\text{ a puncture loop}).
\]
Require $\rho(a)$ loxodromic and normalize its attracting and repelling fixed points and the $\rho(b)$-image of the first to $\infty,0,1$. For the true representation they are distinct. Otherwise $\rho(a)$ and $\rho(bab^{-1})$ are loxodromics in a torsion-free discrete group sharing one fixed point and hence both fixed points, forcing $b$ to preserve that axis and commute with $a$.

Use $\mathrm{PGL}_2(\C)=\PP$ with its projective topology, for example by coding the four entries as a vector $v$ and storing the Hermitian projector $vv^*/(v^*v)$. This avoids duplicating lifts or introducing isolated points at chart boundaries. This is a real semialgebraic problem over the rationals. For the normalized set $X$ require $x\in X$ and
$\exists r>0\ \forall y\in X\ (\|x-y\|<r\Rightarrow x=y)$.
Real quantifier elimination and cell decomposition give its isolated points, a finite list with algebraic entries.

The two geometric points are isolated by Calabi--Weil local rigidity in the closed case \cite[Theorem~5.9]{Kup} or, in the cusped case, the local peripheral trace coordinates of Kapovich \cite{Kap} as stated by Menal-Ferrer and Porti \cite[Corollary 1.3]{MP}, one loop per cusp.

Each puncture orbit gives one cusp and a puncture loop is a nontrivial curve on its torus. Choose a lift of the orientable manifold holonomy \cite{Culler}. Nearby generator matrices lift continuously and the relator signs are locally constant, so they remain representations of the same group. Trace and squared trace give equivalent local coordinates at trace $\pm2$. Irreducible characters determine conjugacy \cite{CS} and the normalization selects a single representative. The conjugator $T$ is unique for a nonelementary faithful discrete image.

The two points are distinct, since otherwise an orientation-reversing isometry would centralize the image with full limit set.

Enumerate nonidentity words $w$ in $\Pi$ using the surface word problem. Discard a point as soon as it fails
\[
 |\tr^2\rho(w)-4|+
 \max_{x\in\{a,b\}}\big|\tr[\rho(w),\rho(x)]-2\big|\ \ge\ 1.       \tag{3}
\]
In (3) the commutator trace means the trace of the commutator of any determinant-one lifts, independent of their signs. A discrete faithful representation passes by J{\o}rgensen's inequality \cite{Jor}. At least one of $a,b$ does not commute with $w$ because the centralizer of a nonidentity surface element is cyclic, and a torsion-free discrete elementary subgroup of $\PP$ is abelian. A nontrivial kernel fails (3), as does nondiscreteness, by taking a sequence of nonidentity elements tending to the identity.

To justify stopping when exactly two remain, suppose $\rho$ is discrete and faithful. Its normalizer is discrete because any sequence of normalizing elements tending to the identity eventually centralizes a finite generating set, hence is eventually trivial. In particular the group generated by $\rho(\Pi)$ and $T$ is discrete. The extension to $\Pi\rtimes_{f_*}\Z$ is faithful since a relation $\rho(w)T^n=1$ would make $f_*^n$ inner. A pseudo-Anosov has infinite order in $\Out(\Pi)$, so $n=0$ and then $w=1$. Write $Y$ for the quotient of $\HH^3$ by this discrete torsion-free extension.

For a closed fiber, $H_3(Y;\Z)=\Z$ by asphericity and comparison with $M_f$, so $Y$ is compact. In the cusped case transport all cusp tori of a compact core of $M_f$ using the group isomorphism. They represent distinct conjugacy classes of maximal rank-two abelian subgroups, hence full rank-two cusps in $Y$. Remove disjoint open cusp neighborhoods of these cusps to obtain $Y_0$.

An isomorphism of the groups is realized by a map from the compact core to $Y_0$, since both are aspherical. On each boundary component its restriction is homotopic into the prescribed torus by the peripheral isomorphism. Apply homotopy extension to obtain a map of pairs of degree $\pm1$ on each torus. If $Y_0$ were noncompact then $H_3(Y_0,\partial Y_0;\Z)=0$. For example, double $Y_0$ along its boundary. The double is a connected noncompact manifold, so its top homology vanishes \cite[Section~3.3]{Hat}. A relative cycle $c$ gives an absolute cycle on the double by subtracting its reflected copy. Restriction to the pair consisting of the double and the second half recovers $[c]$ by excision, proving the vanishing. This contradicts naturality of the boundary map since the sum of the signed fundamental classes in the direct sum over the boundary tori is nonzero. Thus $Y$ has finite volume. Mostow--Prasad rigidity identifies the marked extension with a geometric point or its conjugate. This proves termination.

Finally compute the field of the square subgroup of the extension by the rational-span procedure of Section~\ref{order}. This computation of the invariant trace field works without assuming arithmeticity. For a lattice the field, quaternion and integral trace tests of that section are necessary and sufficient by the arithmeticity criterion \cite{MR}. Alternatively, applying the tests to the fiber suffices. When it passes, the whole extension lies in the arithmetic lattice of Lemma~\ref{normalorder}, hence has finite index in it.
\end{proof}

\secx{An explicit exclusion on the five-punctured sphere}\label{braid}
We illustrate how to eliminate extraneous parabolic solutions in a family for which all arithmetic possibilities can be excluded by hand.

\begin{prop}
For every $n\ge 1$, the pure braid $\sigma_1^{2n}\sigma_3^2\sigma_2^{-2}$ with the outer boundary regarded as a fifth puncture has a hyperbolic nonarithmetic mapping torus. The same holds for every nonzero power.
\end{prop}
\begin{proof}
Let $A,B,C,D$ be the four successive meridians. Use the Artin action \cite[Definition~3.1]{Gemein} in which $\sigma_i$ sends the pair $(x_i,x_{i+1})$ to $(x_i x_{i+1}x_i^{-1},x_i)$ and fixes the other generators. We compose automorphisms from right to left. The product of the meridians is fixed, and the square conjugates the corresponding pair by its product. Write $G=AB$, $H=CD$, $K=BC$. The disjoint curves for $G,H$ form a pants decomposition and the curve for $K$ meets both. Every essential curve disjoint from both pants curves is parallel to one of them and hence meets the middle curve. The two systems fill. Thus Penner's theorem \cite{Pen} applies. The pure braid gives five different cusps. If $L$ conjugates the first pair by $G^n$ and the last by $H$, and $R$ conjugates the middle pair by $K$, the stable letter satisfies
\[
                       TR(Y)T^{-1}=L(Y)\qquad(Y=A,B,C,D).
\]
It centralizes the peripheral element $ABCD$, so is parabolic since it is nonidentity and the centralizer of a parabolic in this torsion-free lattice consists of translations. Let $\chi(T)=1$ and give the meridians value zero.

Use the faithful holonomy, and write $P^u=I+u(P-I)$ for a trace-two unipotent. Normalize
\[
 B=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 C=\begin{pmatrix}1&0\\z&1\end{pmatrix},\qquad q=\tr(BC)=2+z,\quad z\ne0.
\]
The four elements $G^{-n}T,G^{-n}TK,H^{-1}TK,H^{-1}T$ centralize respectively $A,B,C,D$. Write them projectively as $U^{-1}, B^u, C^v,V^{-1}$ with $U,V$ trace-two lifts. Here $\chi(U)=\chi(V)=-1$ projectively, so neither is trivial. The displayed centralizers are groups of translations at the respective fixed points. Thus $U=KB^{-u}$ and $V=KC^{-v}$ projectively. The two traces $2+z(1-u),2+z(1-v)$ must belong to $\{2,-2\}$.

The choice $u=1$ would give $U=BCB^{-1}$, identifying the cusps of $A,C$, and $v=1$ would give $V=B$, identifying those of $D,B$. Therefore
\[
    u=v=w=1+4/z,\qquad U=-KB^{-w},\quad V=-KC^{-w}.
\]
The translation $B^u$ has fibration value one. A real $u$ would be rational by discreteness and would give a power of $B^u$ in $\langle B\rangle$, which is impossible. Thus $q$ is nonreal.

Put $A=U^x,D=V^y$. Lift $T$ as $CV^{y-1}$ by $T=HV^{-1}$. Its trace is $q-zy=\pm2$. The root $y=1$ gives $T=C$, impossible by $\chi$, so $y=w$.

Set $X=TU=\pm G^n$. The element $G$ is loxodromic by type preservation. For exact verification the two matrices and the commutation equation are
\[
 U=\begin{pmatrix}1-q&q^2/z\\-z&q+1\end{pmatrix},\qquad
 V=\begin{pmatrix}3&-1\\4&-1\end{pmatrix},\qquad
 (XG-GX)_{11}=\frac{(q^2+4)(x(q^2+4)+zq)}{z^2}.
\]
If $q^2+4=0$ then $X=-I$, impossible. Thus $x=-zq/(q^2+4)$. In particular $G_{21}=qz^2/(q^2+4)\ne0$. Multiplying gives
\begin{align*}
 h=\tr G&=z+\frac{16}{q^2+4},&\tr(BD)&=6+\frac{16}{z},\\
 k=\tr X&=\frac{(q^2+4)^2}{z^2}-2,&
 X_{21}/G_{21}&=-\frac{(q^2+4)^2}{z^3}.
\end{align*}

If the mapping torus is arithmetic, all the traces here are algebraic integers in one imaginary quadratic field. Indeed the generators are parabolic and each trace-two lift $P$ satisfies $P=(P^2+I)/2$, so all products belong to the invariant algebra. Integrality follows from $\tr(P')^2=\tr((P')^2)+2$ for an arbitrary lift $P'$. Hence $q$, $16/(q^2+4)$ and $16/z$ are integral. Set $t=q+\bar q$, $N_0=q\bar q$, $R_0=(N_0-4)^2+4t^2$ and $E_0=N_0-2t+4$. Norms and traces give
\[
 t^2<4N_0,\quad R_0,E_0>0,\quad R_0\mid256,\quad E_0\mid256,\quad
 R_0\mid16(t^2-2N_0+8),\quad E_0\mid16(t-4).
\]
Since $R_0\le256$, it suffices to take $1\le N_0\le20$, $-8\le t\le8$. Equivalently choose $R_0=2^j$ with $0\le j\le8$, and for each $t$ in this interval retain only the nonnegative squares $2^j-4t^2$, putting $N_0=4\pm\sqrt{2^j-4t^2}$. Keeping the divisibilities and reducing modulo $q^2-tq+N_0$ yields the following complete small table.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\hline
$(t,N_0)$ & Obstruction or reduced identity\\ \hline
$(2,8)$ & $h=-2$\\
$(-1,2),(1,6)$ & $k=-1$\\
$(2,4),(-2,8),(4,12)$ & $\tr(GT^{-1}),\tr(BT),\tr(G^2T)$ respectively vanish\\
$(1,2)$ & $x=1$\\
$(0,12)$ & $k=h\ne0$, $X_{21}/G_{21}=-1$\\ \hline
\end{tabular}
\end{center}
For instance, when $t=0$ and $N_0=12$ one has $q^2=-12$, $z^3=64$, $h=k=q-4$ and $X_{21}/G_{21}=-1$. In the table the first two rows contradict loxodromicity and the third gives torsion. In the fourth, $U=A$ forces $T=G^nA^{-1}$ projectively, contradicting $\chi(T)=1$. In the last row lengths force $n=1$ and the equal nonzero traces force $X=G$, contradicting the entry ratio. Powers preserve the conclusion by commensurability.
\end{proof}

\Needspace{11\baselineskip}
\section*{Use of artificial intelligence}
The author selected the problem, requested a solution and asked for a detailed review of the proofs, especially termination and completeness. OpenAI's ChatGPT and Codex generated the mathematical arguments, the manuscript and the auxiliary calculations. They also assisted with literature searches, reference checks and revisions. Python and SymPy were used to check sample trace reconstructions and coset tables, the dodecahedral graph, Gram determinants and the identities and short table in Section~\ref{braid}. The proofs above do not require external code. The general enumeration was not implemented. These checks do not constitute formal verification or independent human review.


\begin{thebibliography}{99}
\small\raggedright\interlinepenalty=10000\setlength{\itemsep}{2.5pt plus 0.5pt}\setlength{\parskip}{0pt}
\bibitem{AgT} I.~Agol, \emph{Tameness of hyperbolic 3-manifolds}. \arx{math/0405568}.
\bibitem{AgH} I.~Agol, \emph{The virtual Haken conjecture}, with an appendix by I.~Agol, D.~Groves and J.~Manning, Doc. Math. 18 (2013), 1045--1087.
\bibitem{AFW} M.~Aschenbrenner, S.~Friedl and H.~Wilton, \emph{Decision problems for 3-manifolds and their fundamental groups}, Geom. Topol. Monogr. 19 (2015), 201--236. \href{https://msp.org/gtm/2015/19-1/gtm-v19-n1-p08-s.pdf}{Full text}.
\bibitem{Groups} M.~Aschenbrenner, S.~Friedl and H.~Wilton, \emph{3-Manifold Groups}, \href{https://www.mat.univie.ac.at/~maschenbrenner/pdf/3-manifold-groups.pdf}{survey version}, Theorem 1.10 and (G.9), (K.9), (K.13)--(K.15).
\bibitem{Bar} F.~Baroni, \emph{Uniformly polynomial-time classification of surface homeomorphisms}, Math. Ann. 392 (2025), 3247--3298. \arx{2402.00231}.
\bibitem{BPR} S.~Basu, R.~Pollack and M.-F.~Roy, \emph{Algorithms in Real Algebraic Geometry}, second ed., Algorithms Comput. Math. 10, Springer, 2006.
\bibitem{K3} R.~\.Inan\c{c} Baykur, R.~C.~Kirby and D.~Ruberman (eds.), \emph{K3: A New Problem List in Low-Dimensional Topology}, Math. Surveys Monogr. 295, American Mathematical Society, 2026. \href{https://bpb-us-e2.wpmucdn.com/websites.umass.edu/dist/b/22144/files/2026/04/K3-problem-list-watermarked.pdf}{Problem 2.19}, pp.~100--101 of the preliminary version, proposed and scribed by N.~Salter.
\bibitem{BGLS} M.~Belolipetsky, T.~Gelander, A.~Lubotzky and A.~Shalev, \emph{Counting arithmetic lattices and surfaces}, Ann. of Math. (2) 172 (2010), 2197--2221.
\bibitem{BH} M.~Bestvina and M.~Handel, \emph{Train-tracks for surface homeomorphisms}, Topology 34 (1995), 109--140.
\bibitem{BMR} B.~H.~Bowditch, C.~Maclachlan and A.~W.~Reid, \emph{Arithmetic hyperbolic surface bundles}, Math. Ann. 302 (1995), 31--60. \doi{10.1007/BF01444486}.
\bibitem{Br} E.~Breuillard, \emph{A height gap theorem for finite subsets of $\mathrm{GL}_d(\overline{\Q})$ and nonamenable subgroups}, Ann. of Math. (2) 174 (2011), 1057--1110.
\bibitem{BGLM} M.~Burger, T.~Gelander, A.~Lubotzky and S.~Mozes, \emph{Counting hyperbolic manifolds}, Geom. Funct. Anal. 12 (2002), 1161--1173.
\bibitem{Burn} W.~Burnside, \emph{On the condition of reducibility of any group of linear substitutions}, Proc. London Math. Soc. (2) 3 (1905), 430--434. \doi{10.1112/plms/s2-3.1.430}.
\bibitem{Buser} P.~Buser, \emph{Geometry and Spectra of Compact Riemann Surfaces}, Progr. Math. 106, Birkh\"auser, 1992.
\bibitem{CG} D.~Calegari and D.~Gabai, \emph{Shrinkwrapping and the taming of hyperbolic 3-manifolds}, J. Amer. Math. Soc. 19 (2006), 385--446.
\bibitem{CSW} D.~Calegari, H.~Sun and S.~Wang, \emph{On fibered commensurability}, Pacific J. Math. 250 (2011), 287--317. \doi{10.2140/pjm.2011.250.287}.
\bibitem{Can} R.~D.~Canary, \emph{A covering theorem for hyperbolic 3-manifolds and its applications}, Topology 35 (1996), 751--778.
\bibitem{CEG} R.~D.~Canary, D.~B.~A.~Epstein and P.~L.~Green, \emph{Notes on notes of Thurston}, in Fundamentals of Hyperbolic Manifolds: Selected Expositions, London Math. Soc. Lecture Note Ser. 328, Cambridge University Press, 2006, Part I.
\bibitem{CLM} T.~Cheetham-West, H.~Lee and N.~Miller, \emph{Finiteness of closed arithmetic hyperbolic surface bundles}, preprint (2026). \arx{2609.28188}.
\bibitem{CHL} L.~Chen, S.~Hurtado and H.~Lee, \emph{A height gap in $\mathrm{GL}_d(\overline{\Q})$ and almost laws}, Groups Geom. Dyn. 19 (2025), 899--912. \doi{10.4171/GGD/800}.
\bibitem{CDW} E.~Chesebro, J.~DeBlois and H.~Wilton, \emph{Some virtually special hyperbolic 3-manifold groups}. \arx{0903.5288}.
\bibitem{Cohen} H.~Cohen, \emph{A Course in Computational Algebraic Number Theory}, Grad. Texts in Math. 138, Springer, 1993.
\bibitem{CGHN} D.~Coulson, O.~A.~Goodman, C.~D.~Hodgson and W.~D.~Neumann, \emph{Computing arithmetic invariants of 3-manifolds}, Experiment. Math. 9 (2000), 127--152. \doi{10.1080/10586458.2000.10504641}.
\bibitem{Cox} H.~S.~M.~Coxeter, \emph{Regular Polytopes}, third ed., Dover, 1973.
\bibitem{Culler} M.~Culler, \emph{Lifting representations to covering groups}, Adv. Math. 59 (1986), 64--70.
\bibitem{CS} M.~Culler and P.~B.~Shalen, \emph{Varieties of group representations and splittings of 3-manifolds}, Ann. of Math. (2) 117 (1983), 109--146.
\bibitem{FM} B.~Farb and D.~Margalit, \emph{A Primer on Mapping Class Groups}, Princeton Math. Ser. 49, Princeton University Press, 2012.
\bibitem{FHR} M.~Fr\k{a}czyk, S.~Hurtado and J.~Raimbault, \emph{Topological complexity of arithmetic locally symmetric spaces}, Invent. Math. 244 (2026), 143--164. \arx{2202.13619}, Theorem C.
\bibitem{Gemein} B.~Gemein, \emph{Representations of the singular braid monoid and group invariants of singular knots}, Topology Appl. 114 (2001), 117--140.
\bibitem{Goldman} W.~M.~Goldman, \emph{Trace coordinates on Fricke spaces of some simple hyperbolic surfaces}. \arx{0901.1404}.
\bibitem{GHH} O.~Goodman, D.~Heard and C.~Hodgson, \emph{Commensurators of cusped hyperbolic manifolds}, Experiment. Math. 17 (2008), 283--306. \arx{0801.4815}.
\bibitem{Hag} F.~Haglund, \emph{Finite index subgroups of graph products}, Geom. Dedicata 135 (2008), 167--209.
\bibitem{Hat} A.~Hatcher, \emph{Algebraic Topology}, Cambridge University Press, 2002.
\bibitem{Hummel} C.~Hummel, \emph{Gromov's Compactness Theorem for Pseudo-holomorphic Curves}, Progr. Math. 151, Birkh\"auser, 1997.
\bibitem{Jor} T.~J{\o}rgensen, \emph{On discrete groups of M\"obius transformations}, Amer. J. Math. 98 (1976), 739--749.
\bibitem{KM} J.~Kahn and V.~Markovi\'c, \emph{Counting essential surfaces in a closed hyperbolic three-manifold}, Geom. Topol. 16 (2012), 601--624. \doi{10.2140/gt.2012.16.601}.
\bibitem{Kap} M.~Kapovich, \emph{Hyperbolic Manifolds and Discrete Groups}, Progr. Math. 183, Birkh\"auser, 2001.
\bibitem{Ker} S.~P.~Kerckhoff, \emph{The Nielsen realization problem}, Ann. of Math. (2) 117 (1983), 235--265.
\bibitem{Kup} G.~Kuperberg, \emph{Algorithmic homeomorphism of 3-manifolds as a corollary of geometrization}. \arx{1508.06720}, Section 5.
\bibitem{MR} C.~Maclachlan and A.~W.~Reid, \emph{The Arithmetic of Hyperbolic 3-Manifolds}, Grad. Texts in Math. 219, Springer, 2003.
\bibitem{Man} J.~Manning, \emph{Algorithmic detection and description of hyperbolic structures on closed 3-manifolds with solvable word problem}, Geom. Topol. 6 (2002), 1--26. \arx{math/0102154}.
\bibitem{Mard} A.~Marden, \emph{The geometry of finitely generated Kleinian groups}, Ann. of Math. (2) 99 (1974), 383--462.
\bibitem{Pap} D.~Margalit, B.~Strenner, S.~J.~Taylor and S.~\"O.~Yurtta\c{s}, \emph{Quadratic-time computations for pseudo-Anosov mapping classes}. \arx{2408.07596}.
\bibitem{Masters} J.~D.~Masters, \emph{Counting immersed surfaces in hyperbolic 3-manifolds}, Algebr. Geom. Topol. 5 (2005), 835--864.
\bibitem{McC} J.~D.~McCarthy, \emph{Normalizers and centralizers of pseudo-Anosov mapping classes}, \href{https://users.math.msu.edu/users/mccarthy/publications/normcent.pdf}{preprint}, 1982, revised June 8, 1994.
\bibitem{MP} P.~Menal-Ferrer and J.~Porti, \emph{Local coordinates for $\mathrm{SL}(n,\C)$-character varieties of finite-volume hyperbolic 3-manifolds}, Ann. Math. Blaise Pascal 19 (2012), 107--122. \doi{10.5802/ambp.306}.
\bibitem{MS} J.~W.~Milnor and J.~D.~Stasheff, \emph{Characteristic Classes}, Ann. of Math. Stud. 76, Princeton University Press, 1974.
\bibitem{Mos} G.~D.~Mostow, \emph{Quasi-conformal mappings in $n$-space and the rigidity of hyperbolic space forms}, Publ. Math. Inst. Hautes \'Etudes Sci. 34 (1968), 53--104.
\bibitem{Page} A.~Page, \emph{Computing arithmetic Kleinian groups}, Math. Comp. 84 (2015), 2361--2390. \arx{1206.0087}.
\bibitem{Pen} R.~C.~Penner, \emph{A construction of pseudo-Anosov homeomorphisms}, Trans. Amer. Math. Soc. 310 (1988), 179--197.
\bibitem{Pra} G.~Prasad, \emph{Strong rigidity of $\Q$-rank 1 lattices}, Invent. Math. 21 (1973), 255--286.
\bibitem{RSY} K.~Rafi, N.~Selinger and M.~Yampolsky, \emph{Centralizers in mapping class groups and decidability of Thurston equivalence}, Arnold Math. J. 6 (2020), 271--290. \doi{10.1007/s40598-020-00150-y}.
\bibitem{Rat} J.~G.~Ratcliffe, \emph{Foundations of Hyperbolic Manifolds}, second ed., Grad. Texts in Math. 149, Springer, 2006.
\bibitem{Rob} D.~J.~S.~Robinson, \emph{A Course in the Theory of Groups}, second ed., Grad. Texts in Math. 80, Springer, 1996.
\bibitem{St} J.~Stallings, \emph{On fibering certain $3$-manifolds}, in Topology of 3-Manifolds and Related Topics, Prentice-Hall, 1962, 95--100.
\bibitem{Sul} D.~Sullivan, \emph{Travaux de Thurston sur les groupes quasi-fuchsiens et les vari\'et\'es hyperboliques de dimension $3$ fibr\'ees sur $S^1$}, S\'eminaire Bourbaki 1979/80, \href{https://www.numdam.org/item/SB_1979-1980__22__196_0/}{Exp.~554}, Lecture Notes in Math. 842, Springer, 1981, 196--214.
\bibitem{Tao} J.~Tao, \emph{Linearly bounded conjugator property for mapping class groups}, Geom. Funct. Anal. 23 (2013), 415--466. \arx{1106.2341}.
\bibitem{Thom} A.~Thom, \emph{Convergent sequences in discrete groups}, Canad. Math. Bull. 56 (2013), 424--433. \arx{1003.4093}.
\bibitem{Th} W.~P.~Thurston, \emph{Hyperbolic structures on 3-manifolds, II: Surface groups and 3-manifolds which fiber over the circle}. \arx{math/9801045}.
\bibitem{ThCube} W.~P.~Thurston, answer to \emph{Totally geodesic surfaces in fibered 3-manifolds}, \href{https://mathoverflow.net/questions/38188/totally-geodesic-surfaces-in-fibered-3-manifolds}{MathOverflow question 38188}, September 9, 2010.
\bibitem{TW} W.~P.~Thurston and J.~R.~Weeks, \emph{The mathematics of three-dimensional manifolds}, Sci. Amer. 251 (1984), no.~1. \doi{10.1038/scientificamerican0784-108}.
\bibitem{Voight} J.~Voight, \emph{Quaternion Algebras}, Grad. Texts in Math. 288, Springer, 2021. \doi{10.1007/978-3-030-56694-4}.
\bibitem{Wise} D.~T.~Wise, \emph{The Structure of Groups with a Quasiconvex Hierarchy}, Ann. of Math. Stud. 209, Princeton University Press, 2021.
\bibitem{Zev} M.~Zevenbergen, \emph{Arithmetic hyperbolic manifolds with bounded rank}, preprint (2026). \arx{2610.18841}.
\end{thebibliography}
\end{document}